\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs,longtable,array,calc}
\usepackage{graphicx,xcolor,fancyvrb}
\usepackage{float}
\usepackage{xurl}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Gallai's conjecture with two exceptional even vertices},pdfauthor={Idris Ali Shaik},pdfsubject={Graph theory; path decomposition},pdfkeywords={Gallai conjecture, path decomposition, even-degree vertices, Lean}}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\title{Gallai's conjecture with two exceptional even vertices}
\author{Idris Ali Shaik\\
\small Independent researcher (unaffiliated)\\
\small \href{mailto:shaikidris@apache.org}{shaikidris@apache.org}\\
\small ORCID: \href{https://orcid.org/0009-0009-9699-9712}{0009-0009-9699-9712}}
\date{5 October 2026}

\begin{document}
\maketitle
\begin{abstract}
Gallai conjectured that every connected finite simple graph on \(n\)
vertices admits an edge partition into at most \(\lceil n/2\rceil\)
simple paths. Botler and Sambinelli proved this when every even-degree
vertex has at most three even neighbours. Fan, Hou and Zhou exempted one
designated even vertex of positive degree and ensured that at least two
paths ended there. Xie obtained the same endpoint conclusion for either
of two adjacent designated even vertices, in separate partitions, when
every other even vertex has at most three even neighbours.

We prove that the same endpoint conclusion holds without requiring the
two designated even vertices to be adjacent. Let \(F\) be the subgraph
induced by the even-degree vertices of a connected finite simple graph
\(G\) on \(n\) vertices, and let \(h,x\) be distinct vertices of \(F\).
Suppose every other vertex of \(F\) has degree at most three in \(F\).
Then for each of \(h\) and \(x\) there is an edge partition into at most
\(\lceil n/2\rceil\) simple paths, at least two of which end at that
vertex. Consequently, Gallai's bound holds whenever at most two vertices
of \(F\) have degree greater than three.

The two choices may use different partitions. We also obtain one
partition with at least two paths ending at each member of the pair,
using at most \(\lfloor n/2\rfloor+1\) paths. At odd order this is
Gallai's bound. At even order the extra path can be necessary: \(K_4\)
minus an edge requires three paths when both degree-two vertices are
prescribed. The ceiling and endpoint bounds are formalized in Lean 4
with Mathlib and registered as PALOMAR-2026-10-04-000006, version 1.

\end{abstract}

\section{1. Introduction and
statements}\label{introduction-and-statements}

A path decomposition partitions the edges of a graph into nonempty
simple paths. Paths in the decomposition may share vertices, but each
edge belongs to exactly one path. Write \(p(G)\) for the minimum number
of paths in such a partition. Gallai's conjecture asserts that \[
p(G)\le \left\lceil\frac{|V(G)|}{2}\right\rceil
\] for every connected finite simple graph \(G\). Several sufficient
conditions depend on the subgraph induced by its even-degree vertices.
We prove the bound when at most two vertices have more than three
neighbours in this subgraph. When there are two such vertices, we can
also require at least two paths to end at either one of them.

A vertex is \emph{even} or \emph{odd} according to the parity of its
degree. Phrases such as ``odd in \(J\)'' specify the graph when it
differs from \(G\).

Let \(EV(G)\) denote the subgraph induced by the vertices of even degree
in \(G\), and put \(F=EV(G)\). The degree \(d_F(v)\) of a vertex in this
subgraph counts its neighbours that have even degree in \(G\). Call
\(v\) an exception when \(d_F(v)>3\).

Botler and Sambinelli proved Gallai's bound when there are no
exceptions; their theorem also gives the stronger floor bound except for
a specified family of odd-order graphs {[}BS, Theorem 13 and Corollary
14{]}. Fan, Hou and Zhou allow a designated even vertex of positive
degree to have arbitrary degree in \(F\) and ensure that at least two
paths end there {[}FHZ, Theorem 5{]}. Xie allows two adjacent designated
even vertices and gives a separate decomposition with this endpoint
property for either one {[}X, Theorem 1.4{]}.

For a decomposition \(\mathcal D\), let \(\mathcal D(v)\) count its
endpoint occurrences at \(v\), and put \(k(G)=\lceil |V(G)|/2\rceil\).
Since the paths are nonempty and simple, \(\mathcal D(v)\ge2\) means
that at least two different paths end at \(v\). A floor decomposition
uses at most \(\lfloor |V(G)|/2\rfloor\) paths, and a ceiling
decomposition uses at most \(k(G)\).

\textbf{Theorem 1.1 (prescribed endpoint).} Let \(G\) be a connected
finite simple graph, and let \(h,x\) be distinct even vertices with
\(d_G(h)>0\). Suppose \[
d_F(v)\le3\qquad(v\in V(F)\setminus\{h,x\}).
\] Then \(G\) has a path decomposition \(\mathcal D\) satisfying \[
|\mathcal D|\le k(G),\qquad \mathcal D(h)\ge2.
\]

Interchanging \(h\) and \(x\) gives the same conclusion with \(x\)
prescribed; the two choices may use different decompositions.

No upper bound is imposed on \(d_F(h)\), \(d_F(x)\), the degrees in
\(G\), or the number of odd vertices.

\textbf{Corollary 1.2.} Let \(G\) be a connected finite simple graph. If
at most two vertices of \(EV(G)\) have degree greater than three in that
subgraph, then \(p(G)\le k(G)\).

\emph{Proof.} If \(G\) has no exception, the bound for graphs with
subcubic \(EV(G)\) applies {[}BS, Theorem 13 and Corollary 14{]} (the
one-vertex graph has the empty decomposition). If \(G\) has exactly one
exception, that vertex has positive degree, and the one-exception
theorem gives the ceiling bound {[}FHZ, Theorem 5{]}. If \(G\) has two
exceptions, both have positive degree; Theorem 1.1, with either one
prescribed, gives the ceiling bound. \(\square\)

In \(K_4\) minus an edge, the two nonadjacent vertices have degree two
and the other two have degree three. Two paths ending at each even
vertex contribute four endpoint occurrences, and each odd vertex needs
at least one more. The total is at least six, whereas two paths have
only four. For odd-order graphs one decomposition has at least two paths
ending at each designated vertex. More generally, Proposition 3.1 gives
this conclusion within \(\lfloor |V(G)|/2\rfloor+1\) paths at every
order.

Removing adjacency strictly enlarges the class in Xie's statement. For
example, \(K_{2,4}\) has precisely two vertices of degree four in \(F\),
which are nonadjacent. Its path bound is already known from planar
results {[}BBB{]}; here it illustrates the difference between the two
hypotheses.

\textbf{Proof sketch.} Adding or deleting the edge \(hx\) makes both
designated vertices odd and leaves an even subgraph of maximum degree at
most three. The published bounds of Section 2 then yield a decomposition
from which we recover two endpoints at each designated vertex, using at
most one path above the floor bound (Section 3). At odd order this is
Gallai's bound.

At even order \(|V(G)|=2m\), first suppose \(h\) is isolated in \(F\).
The cut reductions and edge deletions in Sections 4--5 reduce a minimum
counterexample to one whose even subgraph consists of triangles sharing
\(x\), together with separate triangles and isolates. A shortest path
from the triangles at \(x\) to another even vertex determines the
restoration cases. The contact deletions in Sections 6--7 make \(x\)
odd. Published component bounds then give at most \(m\) paths on \(2m\)
vertices. Lemma 6.1 handles a reserved edge whose final restoration
transfers an endpoint; Section 7 restores all remaining edges and leaves
at least two endpoints at \(h\), without adding a path.

For \(d_F(h)>0\), Section 8 first reduces cuts at \(h\). If \(d_F(h)\)
is odd, deleting all its edges to even neighbours makes \(h\) odd and
leaves at most the exception \(x\). If \(d_F(h)\) is positive and even,
keep one such edge \(hv\) and prescribe \(v\) in the smaller graph. In
both cases, restoration of the missing odd star supplies the two
endpoints at \(h\).

Theorem 1.1, Corollary 1.2, Proposition 3.1 and Corollary 3.2 are
formalized in Lean 4 with Mathlib. Section 10 identifies the
corresponding declarations and their verification record.

\section{2. Published inputs and endpoint
bookkeeping}\label{published-inputs-and-endpoint-bookkeeping}

Deleting an edge set from \(G\) retains the vertex set, including
isolates. The support of the deleted edge set consists of its incident
vertices.

For a graph \(G\) and a path decomposition \(\mathcal D\), endpoint
parity gives \[
\mathcal D(v)\equiv d_G(v)\pmod2,
\] so at least one path ends at every odd vertex. We write
\(\mathcal D(w)=0\) when no path ends at \(w\); such conditions always
refer to the graph currently being decomposed.

Restoring a missing edge \(uv\) \emph{towards} \(u\) means replacing the
current decomposition by one with the same number of paths, one more
endpoint at \(u\), and one fewer at \(v\). The paths may be rearranged
during restoration. The endpoint counts at all other vertices stay
unchanged. For a missing star at \(u\), inward restoration makes this
transfer along each restored edge; outward restoration reverses the
transfers.

We use the following published results.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Subcubic even subgraph.} If the even subgraph of a connected
  graph has maximum degree at most three, it has the floor bound unless
  it is a SET graph {[}BS, Theorem 13{]}. A SET (\textbf{single even
  triangle}) graph has exactly three even vertices forming a triangle,
  and each odd vertex has at least two neighbours in that triangle. SET
  graphs have odd order. For any prescribed vertex \(c\) of a SET graph,
  a ceiling decomposition can be chosen with \(\mathcal D(c)\ge2\)
  {[}BS, Lemma 10 and Corollary 14{]}.
\item
  \textbf{One designated even vertex.} If a connected graph has an even
  vertex \(c\) of positive degree and every other even vertex has at
  most three even neighbours, there is a ceiling decomposition with
  \(\mathcal D(c)\ge2\) {[}FHZ, Theorem 5{]}. If a connected graph has
  no even vertex of positive degree, Lovász's floor bound for graphs
  with at most one even vertex applies {[}L; BS, Theorem 2(a){]}.
\item
  \textbf{Two adjacent designated vertices.} In a connected graph with
  two adjacent designated even vertices, if every other even vertex has
  at most three even neighbours, there is a ceiling decomposition with
  at least two paths ending at either designated vertex separately {[}X,
  Theorem 1.4{]}.
\item
  \textbf{Restoring one edge.} A missing edge \(uv\) can be restored
  towards \(u\), without increasing path count, if \(\mathcal D(v)\)
  exceeds the number of neighbours \(w\) of \(u\) with
  \(\mathcal D(w)=0\). Endpoint counts change by \(+1\) at \(u\), \(-1\)
  at \(v\), and zero elsewhere {[}Fan, Lemma 3.4; BS, Lemma 6{]}.
\item
  \textbf{Half-star lemma.} Let \(\mathcal D\) decompose \(H\), and let
  \(S\) be a nonempty missing star at \(u\). If \(\mathcal D(w)>0\) for
  every \(w\in N_{H+S}(u)\), then for any prescribed edge of \(S\) there
  is a subset \(S'\subseteq S\) containing that edge, of size at least
  \(\lceil |S|/2\rceil\), which can be restored towards \(u\) {[}Fan,
  Lemma 3.6; BS, Lemma 7{]}. The resulting decomposition has the same
  path count, gains \(|S'|\) endpoints at \(u\), and loses one at each
  leaf of \(S'\); all other endpoint counts are unchanged. The
  hypothesis includes both missing-star leaves and retained neighbours.
\end{enumerate}

If a decomposition from inputs 1--3 contains trivial paths (paths with
no edges), each contributes two endpoint occurrences at its vertex.
Discard all such paths. Suppose fewer than two endpoints remain at a
designated vertex \(c\) that had at least two in the input
decomposition. At least one trivial path at \(c\) was discarded, and a
nonempty path contains \(c\) as an internal vertex. Indeed, if \(c\) has
positive even degree, its remaining endpoint count is even and therefore
zero. If \(c\) is an odd vertex of a SET graph, its degree is at least
three and its remaining endpoint count is one. Split a path at \(c\).
Discarding a trivial path at \(c\) saved one path, so the split retains
the original size bound and leaves \(c\) with at least two endpoints.

\textbf{Lemma 2.1 (star restoration).} Suppose a missing star has \(k\)
edges and its centre starts with \(d\) endpoints. Restore a subset of
size \(a\) towards the centre, leaving \(b=k-a\) pending edges. Its
prospective final endpoint count is \[
\sigma=d+a-b=d+2a-k.
\] Suppose every pending leaf has at most two neighbours \(w\) with
\(\mathcal D(w)=0\). All pending edges can be restored outward if
\(\sigma\ge2\). They can also be restored if \(\sigma\ge1\) and some
pending leaf has at most one such neighbour, by leaving that leaf until
last. Thus, when \(\sigma\ge1\), failure is possible only if
\(\sigma=1\) and every pending leaf has two such neighbours. With no
pending edge, restoration is already complete.

\emph{Proof.} With \(r\) edges still pending, the centre has
\(\sigma+r\) endpoints. This is at least three while \(r\ge2\), and at
the last step it exceeds the number of neighbours \(w\) of the recipient
with \(\mathcal D(w)=0\). Input 4 therefore restores the edge. Each
outward addition gives its leaf an endpoint, while at least one endpoint
remains at the centre. The number of such neighbours therefore cannot
increase at any leaf. \(\square\)

In the applications below, the half-star lemma supplies the inward
subset.

An odd missing star whose centre is odd before restoration has
\(\sigma\ge2\). For a centre odd in \(G\) from which \(k\) edges were
removed, parity instead gives \(d\ge\mathbf1[k\text{ even}]\), and a
half-star gives \(\sigma\ge1\). Here \(\mathbf1[P]\) equals \(1\) if
\(P\) holds and \(0\) otherwise.

\textbf{Lemma 2.2 (component budgets).} If all components on a total of
\(N\) vertices have their floor bounds, their union uses at most
\(\lfloor N/2\rfloor\) paths. If one component instead receives its
ceiling, the total is at most \(\lceil N/2\rceil\). Indeed, writing each
component order as twice an integer plus its parity, the sum of all
floors is \((N-o)/2\), where \(o\) is the number of odd components. The
single ceiling can add one only when \(o\ge1\).

\textbf{Lemma 2.3 (gluing).} Suppose two connected edge-disjoint graphs
\(A,B\) meet only at \(c\), with \(d_A(c)>0\) and \(d_B(c)>0\). Joining
one \(c\)-ending path from each side saves one path. If one side has at
least two paths ending at \(c\) and the other has no endpoint there,
split a path through \(c\) on the latter side and join its two arms to
two \(c\)-ending paths on the first side. This also saves one path.
Simplicity follows from the one-vertex intersection, and endpoint counts
away from \(c\) are unchanged.

\textbf{Lemma 2.4 (neighbours with \(\mathcal D(w)=0\) after a star
deletion).} Let \(F=EV(G)\), and obtain a current graph \(J\) by
deleting some edges joining a centre \(c\), even in \(G\), to leaves
that are even in \(G\). If a deleted edge \(cw\) is still missing and
\(d_F(w)\le3\), then for every decomposition \(\mathcal D\) of \(J\), \[
\{v\in N_J(w):\mathcal D(v)=0\}
 \subseteq N_F(w)\setminus\{c\},
\qquad
|\{v\in N_J(w):\mathcal D(v)=0\}|
 \le d_F(w)-1\le2.
\]

\emph{Proof.} Every vertex odd in \(G\) remains odd in \(J\). A
neighbour \(v\) with \(\mathcal D(v)=0\) must be even in \(J\), hence
even in \(G\), and \(c\) is not a current neighbour of \(w\). The same
argument applies after each partial restoration, regardless of the
current parity of \(c\). \(\square\)

\textbf{Lemma 2.5 (trimming a pendant edge).} Add a new leaf \(v'\) at a
vertex \(v\) of \(G\), obtaining \(G^+=G+vv'\), and let \(\mathcal D^+\)
decompose \(G^+\). If the path containing \(vv'\) has at least two
edges, trimming \(vv'\) preserves the path count and adds one endpoint
at \(v\). If it is a one-edge path, discarding it saves one path and
removes one endpoint at \(v\). Endpoint counts at all other vertices of
\(G\) are unchanged. In particular, when \(v\) has positive even degree
in \(G\), one obtains a decomposition with at least two paths ending at
\(v\) and no more paths than \(\mathcal D^+\).

\emph{Proof.} The leaf \(v'\) is an end of the path containing \(vv'\),
so trimming has the stated effects. If \(v\) has positive even degree in
\(G\), its endpoint count in \(\mathcal D^+\) is odd. Trimming a path
with at least two edges therefore leaves at least two endpoints at
\(v\). After discarding a one-edge path, the remaining endpoint count at
\(v\) is even. If it is zero, positive degree ensures that some path
contains \(v\) as an internal vertex. Split it at \(v\). This adds one
path, so the total path count is unchanged. \(\square\)

\section{3. Simultaneous endpoints with one unit of
slack}\label{simultaneous-endpoints-with-one-unit-of-slack}

We first obtain a decomposition with at least two paths ending at each
designated vertex, using at most one path above the floor bound. At odd
order this is Gallai's bound, and Section 4 uses it for odd-order
pieces.

\textbf{Proposition 3.1.} Let \(G\) be a connected finite simple graph,
and let \(h,x\) be distinct positive-degree even vertices. If
\(d_F(v)\le3\) for every even vertex \(v\notin\{h,x\}\), then \(G\) has
a path decomposition \(\mathcal D\) such that \[
|\mathcal D|\le\left\lfloor\frac{|V(G)|}{2}\right\rfloor+1,
\qquad \mathcal D(h),\mathcal D(x)\ge2.
\]

\emph{Proof.} Write \(n=|V(G)|\). First suppose \(hx\notin E(G)\), and
set \(J=G+hx\). This graph is connected and simple, with
\(EV(J)=F-\{h,x\}\) subcubic. It cannot be SET. In a SET graph, the
now-odd vertices \(h,x\) would each have at least two neighbours in the
even triangle, giving at least four edges from \(h,x\) to that triangle.
Each triangle vertex has two even neighbours within the triangle and
degree at most three in \(F\), so at most three such edges can enter the
triangle.

Take a floor decomposition of \(J\). Delete \(hx\) from its unique path,
and let \(t\in\{0,1,2\}\) be the number of empty pieces. After
discarding them, the path count changes by \(1-t\). At a nonempty piece,
the endpoint \(h\) or \(x\) gains one endpoint over its odd endpoint
count in \(J\), and hence has at least two. Only an empty piece can
leave one of these vertices with zero endpoints. Split a path through
each such vertex if needed; positive degree in \(G\) ensures one exists.
At most \(t\) splits suffice, and these splits do not decrease the
endpoint count at the other designated vertex. The total increase is at
most one.

Next suppose \(hx\in E(G)\) is not a bridge. The graph \(J=G-hx\) is
connected, has the same even subgraph \(F-\{h,x\}\), and is non-SET by
the same incidence count. Add \(hx\) as a one-edge path to a floor
decomposition of \(J\). Both \(h\) and \(x\) were odd in \(J\), so each
had at least one endpoint and now has at least two. The path count
increases by one.

Finally suppose \(hx\) is a bridge. Let \(A,B\) be the two components of
\(G-hx\), with \(h\in A\) and \(x\in B\). Both designated vertices are
odd and have positive degree in their respective components. Every other
vertex keeps its parity in \(G\), so both even subgraphs are subcubic.
If neither component is SET, combine floor decompositions and the
one-edge path \(hx\). Each designated vertex had an endpoint by odd
degree, and \(hx\) gives it another. This gives
\(\mathcal D(h),\mathcal D(x)\ge2\) using at most \[
\left\lfloor\frac{|A|}{2}\right\rfloor+
\left\lfloor\frac{|B|}{2}\right\rfloor+1
\le \left\lfloor\frac n2\right\rfloor+1
\] paths, where \(|A|,|B|\) denote the component orders.

Otherwise interchange the sides if necessary so that \(A\) is SET. Input
1 of Section 2 supplies a ceiling decomposition of \(A\) with at least
two endpoints at \(h\). Since \(h\) is odd in \(A\), its endpoint count
is in fact at least three. Give \(B\) a ceiling decomposition. Extend
one \(h\)-ending path of \(A\) by \(hx\); this is simple because
\(x\notin V(A)\). The endpoint count at \(h\) drops by one and remains
at least two, while the odd endpoint count at \(x\) increases by one and
becomes at least two. No path is added. Since \(|A|\) is odd, \[
\left\lceil\frac{|A|}{2}\right\rceil+
\left\lceil\frac{|B|}{2}\right\rceil
=\left\lfloor\frac n2\right\rfloor+1.
\] This also covers the case when both components are SET. \(\square\)

\textbf{Corollary 3.2 (odd order).} Under the hypotheses of Proposition
3.1, if \(|V(G)|\) is odd, the ceiling bound holds with at least two
paths ending at each designated vertex.

\emph{Proof.} The bound in Proposition 3.1 equals
\(\lceil |V(G)|/2\rceil\) at odd order. \(\square\)

Both statements use only the published inputs of Section 2, so Corollary
3.2 can be applied inside the minimum-counterexample arguments that
follow.

At even order the extra path is necessary in general. In \(K_4-hx\), the
vertices \(h,x\) have degree two and the other vertices \(p,q\) have
degree three. Two paths ending at each of \(h,x\) contribute four
endpoint occurrences. Each of the odd vertices \(p,q\) needs at least
one more, so there are at least six endpoint occurrences and hence at
least three paths. The paths \((h,p,q,x)\), \((h,q)\), and \((p,x)\)
achieve the bound.

\begin{figure}[H]
\centering
\includegraphics[width=.80\linewidth,keepaspectratio]{figures/k4-minus-edge.png}
\caption{The three paths partition \(K_4-hx\). The vertices
\(h,x\) have degree two, and \(p,q\) have degree three. Solid, dash--dot
and dotted lines distinguish the paths shown in the legend.}
\label{fig:k4-minus-edge}
\end{figure}

For adjacent \(h,x\), Theorem 1.1 is {[}X, Theorem 1.4{]}. Together with
Corollary 3.2, this shows that a counterexample to Theorem 1.1 has even
order and nonadjacent designated vertices.

\section{4. A prescribed vertex with no even
neighbour}\label{a-prescribed-vertex-with-no-even-neighbour}

Restoring a deleted edge can use up an endpoint at one of its ends. We
first treat the case \(d_F(h)=0\), that is, \(h\) is isolated in \(F\).
Then every neighbour of \(h\) is odd, and the edges we delete and
restore inside \(F\) avoid \(h\). Throughout Sections 4--7, \(h\) is
isolated in \(F\) and \(d_G(h)>0\).

\textbf{Lemma 4.1.} Theorem 1.1 holds when \(d_F(h)=0\).

\emph{Proof (Sections 4--7).} Suppose Lemma 4.1 fails. Among triples
\((G,h,x)\) satisfying its hypotheses, choose a counterexample
minimizing \((|V(G)|,|E(G)|)\) lexicographically. If \(x\) were not an
actual exception, the one-exception input {[}FHZ{]} would give
\(\mathcal D(h)\ge2\). Thus \(x\) is an exception and has positive
degree. Corollary 3.2 makes the order even, say \(2m\).

\textbf{Cuts.} The vertex \(x\) is not a cut vertex. Suppose it is. Form
two nontrivial sides \(A\) and \(B\) meeting only at \(x\), with
\(h\in A\): place the component of \(G-x\) containing \(h\) in \(A\),
and every other component in \(B\). The local degrees \(d_A(x)\) and
\(d_B(x)\) sum to the even number \(d_G(x)\), so they are both even or
both odd. Every vertex other than \(x\) keeps its degree, so only \(x\)
can change parity, and \(x\) is even in a side only when its local
degree there is even. Hence every even vertex other than \(x\) still has
at most three even neighbours in each side. Since \(h\) is isolated in
\(F\), it is not adjacent to the even vertex \(x\); it keeps positive
degree and stays isolated in the even subgraph of \(A\). The orders
satisfy \(|A|+|B|=2m+1\), so the two ceiling bounds sum to \(m+1\).

If both local degrees are odd, then \(x\) is odd in each side. The side
\(A\) has an even subgraph of maximum degree at most three, and
{[}FHZ{]} gives a ceiling decomposition with \(\mathcal D(h)\ge2\). The
even subgraph of \(B\) has maximum degree at most three, and the ceiling
bound in input 1 of Section 2 applies. Each side has an endpoint at
\(x\). Lemma 2.3 joins one such path and saves one path. The resulting
decomposition of \(G\) has at most \(m\) paths and
\(\mathcal D(h)\ge2\).

If both local degrees are even, then each is at least two, so \(x\) is
even and has positive degree in each side. By minimality, Lemma 4.1
applies to \(A\), which has fewer vertices than \(G\), and gives
\(\mathcal D(h)\ge2\). On \(B\), the vertex \(x\) is the only possible
exception, so {[}FHZ{]} gives at least two paths ending at \(x\). The
endpoint count of \(x\) in \(A\) is even. If it is nonzero, Lemma 2.3
joins one \(x\)-ending path from each side. If it is zero, the same
lemma splits a path through \(x\) and joins both arms to the two
\(x\)-ending paths in \(B\). Either operation saves one path and does
not change the endpoints at \(h\). The total is again at most \(m\).

An even vertex \(c\notin\{h,x\}\) cannot separate \(h\) from \(x\).
Suppose it does. Let \(A\) be the subgraph induced by \(c\) and the
component of \(G-c\) containing \(h\), and let \(B\) be induced by \(c\)
and all remaining components, including the one containing \(x\). Both
sides are connected and nontrivial and meet only at \(c\). Their local
degrees \(d_A(c)\) and \(d_B(c)\) sum to the even number \(d_G(c)\), so
they have the same parity. Vertices other than \(c\) keep their degrees
and parities, and \(c\) is even in a side only when its local degree
there is even. Only \(x\) is exceptional in \(G\), so \(d_F(c)\le3\),
and \(c\) has at most three even neighbours in either side. Every other
even vertex except \(x\) likewise has at most three even neighbours in
each side. Since \(h\) is isolated in \(F\), it is not adjacent to
\(c\); it keeps positive degree and stays isolated in the even subgraph
of \(A\). The side orders again sum to \(2m+1\).

If both local degrees are odd, then \(c\) is odd in each side, so each
decomposition has an endpoint at \(c\). The side \(A\) does not contain
\(x\), and {[}FHZ{]} gives \(\mathcal D(h)\ge2\). The side \(B\) has
\(x\) as its only possible exception, and {[}FHZ{]} gives its ceiling
bound. Lemma 2.3 saves one path, leaving at most \(m\) paths.

If both local degrees are even, then \(c\) is even and has positive
degree in each side, and exactly one side has odd order. When \(B\) is
the odd side, Corollary 3.2 applied to \(c\) and \(x\) gives two paths
ending at each within the ceiling of \(B\), while \(EV(A)\) has maximum
degree at most three and {[}FHZ{]} gives \(\mathcal D(h)\ge2\). When
\(A\) is the odd side, Corollary 3.2 gives two paths ending at each of
\(h,c\) in \(A\), while \(B\) has \(x\) as its only possible exception
and {[}FHZ{]} gives its ceiling bound. In each subcase the odd side has
two endpoints at \(c\). On the even side the endpoint count at \(c\) is
even. Lemma 2.3 joins one \(c\)-ending path from each side, or, when no
path ends at \(c\) on the even side, splits a path through \(c\) and
joins both arms. The saved path leaves at most \(m\) paths and
\(\mathcal D(h)\ge2\).

\textbf{Hanging SETs.} Components away from \(h\) will need their floor
bounds, which a SET component may fail to have. Suppose an induced SET
subgraph \(K\), avoiding \(h,x\), has the single boundary edge \(aq\),
where \(q\in K\) is even in \(G\). Keep \(q\) and \(aq\), deleting the
other vertices of \(K\). Since \(aq\) is the only edge leaving \(K\) and
is kept, every vertex outside \(K\) keeps its degree and parity. The
vertex \(q\) becomes an odd leaf; \(h\) keeps positive degree and stays
isolated in the even subgraph. Indeed \(a=h\) is impossible because
\(q\) was even. The reduced graph has fewer vertices, so minimality
gives Lemma 4.1 there. Take a SET ceiling decomposition of \(K\). The
vertex \(q\) is odd within \(K\); join paths ending there. The total is
\[
\frac{2m-|K|+1}{2}+\frac{|K|+1}{2}-1=m.
\] This excludes such hanging SET subgraphs.

\textbf{Parity at \(x\).} If \(d_F(x)\) is odd, delete its entire
even-neighbour star, obtaining \(J\). Since \(d_G(x)\) is even and
\(d_F(x)\) is odd, \(x\) has a neighbour that is odd in \(G\); as \(x\)
is not a cut vertex, \(J\) is connected. Its even subgraph has maximum
degree at most three, and \(h\) keeps positive degree and stays isolated
in it. Apply {[}FHZ{]} at \(h\). The missing star has odd size and its
centre is odd. Every neighbour of \(x\) in the graph with the star
restored is odd in \(J\), so at least one path ends at each, as required
by the half-star input. No leaf is \(h\), since \(d_F(h)=0\); each leaf
therefore has degree at most three in \(F\). By Lemma 2.4, every pending
leaf has at most two neighbours \(w\) with \(\mathcal D(w)=0\)
throughout restoration. Lemma 2.1 restores the star while keeping
\(\mathcal D(h)\ge2\). Hence \(d_F(x)\) is even and at least four.

\section{\texorpdfstring{5. Structure when \(h\) is isolated in
\(F\)}{5. Structure when h is isolated in F}}\label{structure-when-h-is-isolated-in-f}

Write \(W_r(x)\) for \(r\) triangles sharing their centre \(x\) and
otherwise vertex-disjoint. This graph is a \emph{windmill}. Each
triangle is a \emph{petal}, and its two vertices other than \(x\) are
its private vertices. The edges joining them to \(x\) are the petal's
\emph{spokes}; the edge joining the private vertices is its \emph{mate
edge}.

\textbf{The component of \(x\).} Suppose a vertex \(a\) with
\(d_F(a)=3\) lies in this component. Choose a shortest path in \(F\)
from \(x\) to such a vertex. Write it as \(v_0v_1\ldots v_t\), with
\(v_0=x\) and \(v_t=a\). Its internal vertices have degree two in \(F\);
let \(q,r\) be the other even neighbours of \(a\). Delete the path and
\(aq,ar\), and add a new pendant edge \(hh'\). The added leaf makes the
total order \(2m+1\), so floor decompositions of all components use at
most \(m\) paths; Lemma 2.5 recovers two endpoints at \(h\) when the
pendant is trimmed. The vertices \(x,a,q,r,h,h'\) become odd; internal
path vertices become isolated in the even subgraph. Call the resulting
graph \(J\). Its even subgraph has maximum degree at most three.

A SET component can contain none of those even isolates, nor \(a\), nor
the component containing \(hh'\). Its even triangle consists of vertices
of \(F\) with degree at most three, so at most three edges of \(F\)
leave that triangle. It can therefore contain at most one of \(x,q,r\),
each of which would require two such incidences. Connectedness of \(G\)
forces it to meet the deleted-edge support, so it contains exactly one
of these three vertices and no other deleted-edge endpoint. No deleted
edge is internal to the component; it is therefore induced in \(G\),
with a unique boundary edge. If it contains \(x\), that edge is the
first edge of the chosen path, making \(x\) a cut vertex. Otherwise the
boundary is \(aq\) or \(ar\), giving an excluded hanging SET whose
boundary vertex was even in \(G\). Every component thus has a floor
decomposition. Their total order is \(2m+1\), so they use at most \(m\)
paths.

For \(1\le i<t\), restore \(v_{i-1}v_i\) towards \(v_i\). The first
donor \(x\) is odd, and each addition makes its recipient an endpoint of
a path for the next step. All retained neighbours of a recipient are
unchanged odd vertices, so input 4 of Section 2 applies. At \(a\), apply
the three-edge half-star prescribing its predecessor edge; at least two
inward additions give \(a\) at least three endpoints. Any pending leaf
\(w\) is \(q\) or \(r\), hence neither \(h\) nor \(x\). Every vertex odd
in \(G\) and the new leaf \(h'\) remain odd, while \(aw\) is absent. Its
neighbours \(v\) with \(\mathcal D(v)=0\) therefore belong to
\(N_F(w)\setminus\{a\}\), of size at most two. Input 4 restores the
pending edge because \(a\) has at least three endpoints. Lemma 2.5 trims
\(hh'\) and gives \(\mathcal D(h)\ge2\) with no extra path. This
contradicts the counterexample.

The same path deletion and pendant construction excludes a vertex \(a\)
in the component of \(x\) with \(d_F(a)=1\). Its terminal vertex becomes
odd with no even neighbour. A SET could meet the deleted-edge support
only at \(x\), contradicting the fact that \(x\) is not a cut vertex.
Restore the path in the same order and trim the pendant by Lemma 2.5.
Every non-\(x\) vertex in the component thus has degree two in \(F\).
Removing \(x\) leaves disjoint paths: a cycle avoiding \(x\) would have
been a separate component of \(F\). Each path has both ends adjacent to
\(x\), so the component is a union of cycles sharing only \(x\).

If one such cycle has length at least four, take consecutive
\(x,a,b,c\), delete \(xa,bc\), and add \(hh'\). The vertices \(a,b\) are
odd with no even neighbour, \(c\) has at most one, and the component
containing \(hh'\) is not SET. A SET component could meet the
deleted-edge support only at \(x\), again making \(x\) a cut vertex.
Give every component a floor decomposition. Restore \(bc\) towards
\(b\), whose retained neighbours are all odd. Then restore \(xa\)
towards \(a\): its neighbour \(b\) has just gained an endpoint, and its
other retained neighbours are odd. The donors \(c\) and \(x\) are odd
when used, so input 4 applies at both steps. Trim the pendant by Lemma
2.5. Therefore the component is \(W_r(x)\). Since \(2r=d_F(x)\ge4\), we
have \(r\ge2\).

\textbf{Ordinary components.} Let \(F_0\) consist of the other
components of \(F\). In particular, \(h\) is an isolate in \(F_0\).

An even vertex \(w\in F_0\) cannot have a unique even neighbour \(v\).
Delete \(wv\). If this separates \(h,x\), an even endpoint of that
bridge separates them, contrary to the cut argument. Otherwise \(h\) has
positive even degree and is isolated in the even subgraph of their
common component. The deletion cannot increase any degree in the even
subgraph. This component has fewer edges than \(G\), and fewer vertices
if the deletion disconnects \(G\); minimality therefore gives Lemma 4.1
there. Any other component containing \(w\) is non-SET since \(w\) is
now odd with no even neighbour. A SET on the \(v\)-side is induced in
\(G\) and has the unique boundary edge \(wv\), so it is an excluded
hanging SET. One ceiling and the other floors use at most \(m\). Restore
\(wv\) towards \(w\), keeping \(\mathcal D(h)\ge2\).

If \(u\in F_0\) has three even neighbours, delete its three-edge even
star. The vertices \(h,x\) remain in one component, since otherwise the
even vertex \(u\) would separate them. By the same minimality check,
Lemma 4.1 applies to their common component. Every other component is
non-SET: \(u\) has no even neighbour, and the same triangle-incidence
count allows a SET to contain only one leaf that became odd. No deleted
edge is internal to it, and its sole boundary is that leaf's edge to
\(u\), again giving an excluded hanging SET. Restore the three-edge star
inward and its at-most-one remaining edge outward. Each leaf is neither
\(h\) nor \(x\), so Lemma 2.4 gives at most two neighbours \(w\) with
\(\mathcal D(w)=0\) at a pending leaf. The centre has at least three
endpoints for the outward step, and \(h\) is untouched.

It remains to exclude a cycle \(w_0\ldots w_{l-1}w_0\) in \(F_0\) of
length \(l\ge4\). Write \(e_i=w_iw_{i+1}\), with indices modulo \(l\).
For each index \(j\), choice \(j\) deletes the two cycle edges
\(e_{j-1}\) and \(e_{j+1}\). The four endpoints of those edges become
odd and have at most one even neighbour. The edge \(e_j\) survives, so
the two-vertex arc \(\{w_j,w_{j+1}\}\) remains joined. The complementary
arc from \(w_{j+2}\) to \(w_{j-1}\) remains joined by the other
surviving cycle edges. The choice is bad when \(h\) and \(x\) lie in
different components of the resulting graph, and good when they lie in
the same component.

Some choice is good. Delete every cycle edge, and call the contact set
of a component its set of vertices on the cycle. Connectedness of \(G\)
gives every component a nonempty contact set. If choice \(j\) is bad,
\(h\) and \(x\) lie in different components of this finer graph, and no
contact set meets both arcs: a component meeting both would join them.
The contact sets of \(h\) and \(x\) therefore lie on opposite arcs. Let
\(Z\) be the component containing the member of \(\{h,x\}\) whose
contact set lies on \(\{w_j,w_{j+1}\}\).

If choice \(j+1\) were also bad, its two-vertex arc would be
\(\{w_{j+1},w_{j+2}\}\), and the complement of that arc would contain
\(w_j\). The contact set of \(Z\) could not meet both of these new arcs,
so it could not contain both \(w_j\) and \(w_{j+1}\). Being nonempty and
contained in that pair, it would consist of exactly one of them.
Deleting that even vertex separates the member of \(\{h,x\}\) lying in
\(Z\) from the other, contrary to the cut reduction. Consecutive choices
cannot both be bad. The same counting applies when \(l=4\), where the
complementary arc is a single edge.

Use a good choice. In the common component, \(h\) has positive even
degree and is isolated in the even subgraph. The bounds on degrees in
the even subgraph are inherited. This component has fewer edges, so
minimality gives Lemma 4.1 there. Every other component contains one of
the four endpoints of the deleted edges, which are odd with at most one
even neighbour, and is therefore non-SET. One ceiling and floors
elsewhere give \(m\) paths. Restore \(e_{j+1}\) towards \(w_{j+1}\),
then \(e_{j-1}\) towards \(w_j\). The first restoration gives
\(w_{j+1}\) an endpoint, which the second restoration needs. No endpoint
at \(h\) changes. Every vertex of \(F_0\) now has degree zero or two in
\(F\), so each nontrivial component is a cycle; the long-cycle reduction
leaves only triangles. We have obtained \[
F=W_r(x)\ \dot\cup\ \text{triangles and isolated vertices},
\qquad h\text{ an isolate},\quad d_G(h)>0. \tag{K}
\]

\begin{figure}[H]
\centering
\includegraphics[width=.95\linewidth,keepaspectratio]{figures/even-subgraph-structure.png}
\caption{One instance of (K), with three petals at \(x\), one
ordinary triangle and the isolate \(h\). The private pairs are
\(p_i,q_i\). This drawing shows \(F\); the odd neighbours of \(h\) in
\(G\) lie outside it.}
\label{fig:even-subgraph-structure}
\end{figure}

\section{6. Restoring contacts with a reserved
edge}\label{restoring-contacts-with-a-reserved-edge}

After Section 5, the only exception is the centre \(x\) of the windmill.
Delete all but at most one edge from an odd vertex \(u\) to the
windmill. Depending on the contacts, also delete at most one spoke and
one mate edge, so that exactly one deleted edge meets \(x\). Thus \(x\)
becomes odd. One further edge \(uv\), with \(v\) outside the windmill,
is deleted as well and restored last: it carries an endpoint from \(u\)
to \(v\). In Section 7 this endpoint either gives \(h\) its second
endpoint or starts the restoration at \(v\).

Let a vertex \(u\), odd in \(G\), have a nonempty set of even neighbours
in \(W_r(x)\). Define:

\begin{itemize}
\tightlist
\item
  \(\eta=\mathbf1[ux\in E(G)]\);
\item
  \(n_1\) counts \emph{single petals}, in which \(u\) meets exactly one
  private vertex;
\item
  \(n_2\) counts \emph{double petals}, in which \(u\) meets both private
  vertices.
\end{itemize}

In a single petal \((p,q)\), \(p\) is the contact. The following
preparations specify a set \(C\) of deleted \(u\)-contact edges,
including \(ux\) when \(\eta=1\). Rules E1--E5 cover every nonempty
contact pattern.

An asterisk subscript, as in \(q_*\), marks a private vertex of a petal
chosen for that rule; \(p'\) is the private vertex whose contact edge
\(up'\) is kept, and \(q'\) is its mate.

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Rule
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Contact pattern
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Deleted contact edges \(C\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Other deletions
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
E1 & \(\eta=0,\ n_1\) odd & All & \(xq_*\), in a single petal \\
E2 & \(\eta=0,\ n_1\) even, \(n_2\ge1\) & All except \(uq_*\) &
\(xq_*\), in a double petal \\
E3 & \(\eta=1,\ n_1\) even & All, including \(ux\) & None \\
E4 & \(\eta=1,\ n_1\) odd & All except \(up'\) & \(p'q'\), in a single
petal \\
E5 & \(\eta=0,\ n_1\ge2\) even, \(n_2=0\) & All except \(up'\) &
\(p'q'\) and \(xq_*\), in different single petals \\
\end{longtable}
}

The respective values of \(|C|\) are
\(n_1+2n_2,n_1+2n_2-1,1+n_1+2n_2,n_1+2n_2,n_1-1\). They are odd. Exactly
one deleted edge is incident with \(x\). Every touched private vertex is
odd after these deletions. For \(\eta=1\), the parity of \(n_1\) selects
E3 or E4. For \(\eta=0\), odd \(n_1\) selects E1; even \(n_1\) selects
E2 when \(n_2\ge1\) and E5 otherwise. In the last case, nonempty contact
gives \(n_1\ge2\).

\begin{figure}[H]
\centering
\includegraphics[width=.95\linewidth,keepaspectratio]{figures/e1-e5-preparations.png}
\caption{Representative instances of E1--E5 in \(G\). Dashed
edges are deleted; solid edges are kept. Only selected petals and
contact edges are shown. Other petals and the reserved edge \(uv\) are
omitted.}
\label{fig:e1-e5-preparations}
\end{figure}

\textbf{Lemma 6.1 (reserved-edge restoration).} In addition delete
\(uv\), with \(v\) outside the windmill. Suppose other preparations (as
in Section 7) avoid this windmill and \(u\). Let \(\mathcal D_0\)
decompose the graph after all deletions. Assume the following conditions
hold during restoration:

\begin{itemize}
\tightlist
\item
  \textbf{(i)} \(\mathcal D(w)\ge1\) for each retained neighbour \(w\)
  of \(u\) outside \(W_r(x)\cup\{v\}\);
\item
  \textbf{(ii)} \(\mathcal D(w)\ge1\) for each retained neighbour \(w\)
  of \(v\) until \(uv\) is restored;
\item
  \textbf{(iii)} \(\mathcal D(w)\ge1\) for every vertex \(w\ne u\) that
  is odd in \(G\) and adjacent to a private vertex.
\end{itemize}

The edges deleted by E1--E5, together with \(uv\), can be restored
without increasing the number of paths; the other deleted edges remain
absent. The resulting decomposition \(\mathcal D_1\) satisfies
\(\mathcal D_1(u)\ge1\) and \(\mathcal D_1(v)\ge\mathcal D_0(v)+1\).
Endpoint counts change only at \(u,v,x\) and touched private vertices.

\emph{Proof.} The vertex \(u\) lost an even number of edges and is odd.
First restore \(p'q'\) towards \(p'\) in E4/E5, using
\(\mathcal D(x),\mathcal D(u)\ge1\). Restore \(xq_*\) towards \(q_*\) in
E1/E2/E5, using an endpoint at its mate and also at \(u\) in E2. Now
\(\mathcal D(w)\ge1\) at each retained contact vertex \(w\). Apply the
half-star lemma to \(C\): the current graph is the graph being
decomposed, its hypothesis is checked in the current graph with \(C\)
added, and \(uv\) is absent from both. Prescribe \(ux\) in E3/E4, since
its untouched private neighbours may have endpoint count zero. The star
and centre are odd. A pending private vertex has no current edge to
\(u\), and every other neighbour odd in \(G\) has an endpoint by (iii).
The only neighbours \(w\) with possibly \(\mathcal D(w)=0\) are its mate
and \(x\). Hence restoration leaves \(\mathcal D(u)\ge2\). When
\(|C|=1\), the half-star subset is the entire contact set, so the sole
inward restoration already gives this bound. Restore \(uv\) towards
\(v\); every retained neighbour \(w\) of \(v\) has
\(\mathcal D(w)\ge1\), and \(\mathcal D(u)\ge1\) remains. \(\square\)

\textbf{Example (one single-petal contact).} Let \(u\), odd in \(G\),
have exactly two even neighbours: \(p\), in a petal \((p,q)\) of the
windmill, and the prescribed vertex \(h\). Here \(\eta=0\) and
\(n_1=1\), so rule E1 deletes \(up,xq\); take \(uh\) as the reserved
edge. After these three deletions, \(u,x,p,q,h\) are odd, and every
other vertex that was odd in \(G\) keeps its degree.

\begin{figure}[H]
\centering
\includegraphics[width=.95\linewidth,keepaspectratio]{figures/e1-endpoint-transfers.png}
\caption{The selected petal and the two contacts of \(u\).
Dashed edges are deleted. The arrows show the endpoint transfers in
steps 1--3 below; other incident edges are omitted.}
\label{fig:e1-endpoint-transfers}
\end{figure}

Starting with any decomposition of this graph, restore the edges as
follows:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Restore \(xq\) towards \(q\). The retained neighbours of \(q\) are
  \(p\) and unchanged odd vertices, so input 4 applies using an endpoint
  at \(x\).
\item
  Restore \(up\) towards \(u\). The retained neighbours of \(u\) are
  unchanged odd vertices, and \(p\) still has an endpoint. This gives
  \(\mathcal D(u)\ge2\).
\item
  Restore \(uh\) towards \(h\). The retained neighbours of \(h\) are
  unchanged odd vertices, so input 4 applies. The endpoint count at
  \(h\) increases from an odd positive value, giving
  \(\mathcal D(h)\ge2\), while \(\mathcal D(u)\ge1\) remains.
\end{enumerate}

The three restorations use no additional path.

\section{\texorpdfstring{7. Completing the proof when \(h\) is
isolated in
\(F\)}{7. Completing the proof when h is isolated in F}}\label{completing-the-proof-when-h-is-isolated-in-f}

Connectivity gives a path from the windmill to another even vertex. Its
length decides how Lemma 6.1 is combined with the restoration of edges
to ordinary components.

Choose a shortest path in \(G\) from \(W_r(x)\) to an even vertex
outside it. Such a vertex exists because \(h\) is outside and has
positive degree. The internal vertices are odd and the length is at
least two. The three cases are length at least three, length two with an
even contact only at \(h\) outside the windmill, and length two with
other ordinary contacts.

In each case let \(J\) be the graph after the deletions. It has \(2m\)
vertices, \(x\) is odd in \(J\), and \(EV(J)\) has maximum degree at
most three. If \(h\) remains even, {[}FHZ{]} gives the ceiling bound and
two endpoints at \(h\) on its component. A component avoiding \(h\)
receives a floor bound once it contains either an odd vertex with at
most one even neighbour or an even vertex of degree at most one in
\(EV(J)\): either vertex rules out an odd SET component. We call such a
vertex a \emph{witness}. Lemma 2.2 then gives at most \(m\) paths in
total. If \(h\) becomes odd with no even neighbour, its component also
receives a floor bound. The preparations in each case supply these
witnesses.

\subsection{Two consecutive odd internal
vertices}\label{two-consecutive-odd-internal-vertices}

For length at least three, let \(u,v\) be the first two internal
vertices. All even neighbours of \(u\) lie in the windmill, and \(v\)
has no even neighbour there. At length at least four \(v\) has no even
neighbour; at length three it can meet ordinary components.

Keep \(vh\) if present. Prepare every other contacted ordinary component
using the following table, where the stated vertices are the contacts of
\(v\). The deletions in this table are called \emph{regular
preparations}.

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
Component & Contacts & Deleted edges \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
I: Isolate \(A\) & \(A\) & \(vA\) \\
T1: Triangle \(ABC\) & \(A\) & \(vA,BC\) \\
T2: Triangle \(ABC\) & \(A,B\) & \(vA,BC\) \\
T3: Triangle \(ABC\) & \(A,B,C\) & \(vA,vB,vC\) \\
\end{longtable}
}

\begin{figure}[H]
\centering
\includegraphics[width=.95\linewidth,keepaspectratio]{figures/ordinary-contact-preparations.png}
\caption{The regular preparations in the table. Dashed edges are
deleted; solid edges are kept. The triangle edges lie in \(F\), and
\(v\) is odd in \(G\). Other neighbours of \(v\) are omitted.}
\label{fig:ordinary-contact-preparations}
\end{figure}

Delete \(uv\) and prepare \(u\)'s windmill contacts by E1--E5. Among
vertices odd in \(G\), only \(v\) can become even; its only possible
even neighbour is then \(h\). The vertex \(h\) remains even and has
positive degree. Every other component meets the deleted-edge support,
since \(G\) was connected. The vertices \(u,v\) have at most one even
neighbour, and every other support vertex except \(x\) is odd with at
most one even neighbour or even with degree at most one in \(EV(J)\). If
the component contains \(x\), a retained spoke places a private vertex
with one of these properties in that same component; at least one spoke
remains because \(r\ge2\) and at most one was deleted. Thus each such
component has a witness. Use {[}FHZ{]} with \(\mathcal D(h)\ge2\) on its
component and floors elsewhere. The total is at most \(m\).

The ordinary preparations avoid the windmill and \(u\). The conditions
of Lemma 6.1 hold throughout restoration:

\begin{itemize}
\tightlist
\item
  \textbf{(i)} The retained neighbours of \(u\) outside the windmill are
  unchanged odd vertices.
\item
  \textbf{(ii)} The retained neighbours of \(v\) are \(h\), the odd
  vertex \(B\) in each regular T2 preparation, and unchanged odd
  vertices.
\item
  \textbf{(iii)} The vertex \(v\) has no windmill neighbour, so every
  vertex other than \(u\) that is odd in \(G\) and adjacent to a private
  vertex stays odd.
\end{itemize}

Apply Lemma 6.1 to restore \(u\)'s side and \(uv\). If \(k\) ordinary
\(v\)-edges were removed, then before \(uv\) is restored \(v\) has lost
\(k+1\) edges, so its endpoint count before restoration is at least
\(\mathbf1[k\text{ odd}]\). Lemma 6.1 adds one, giving
\(\mathcal D(v)\ge1+\mathbf1[k\text{ odd}]\).

Restore every prepared \(BC\) towards \(B\): its retained neighbours are
all odd in T1; in T2, \(v\) also remains adjacent and
\(\mathcal D(v)\ge1\). Thus input 4 of Section 2 applies. In particular,
\(B\) now has at least two endpoints.

All retained \(v\)-neighbours have \(\mathcal D(w)\ge1\), so apply the
half-star lemma to the missing edges at \(v\). For odd \(k\),
\(\sigma\ge3\). For even \(k\), \(\sigma\ge1\).

In a failure, every pending leaf would have two neighbours \(w\) with
\(\mathcal D(w)=0\). An isolate contact has none, and a one- or
two-contact triangle's contact \(A\) has at most one, since \(B\)
retains its endpoints. These contacts must therefore be selected. In a
three-contact triangle, both mates \(w\) of a pending contact can have
\(\mathcal D(w)=0\) only if both were selected. Thus each component
contributes at least one to \(a-b\). For even \(k>0\) this contradicts
\(\sigma=1\), which requires \(a-b=0\); for \(k=0\) there is nothing to
restore. All moves keep \(\mathcal D(h)\ge2\).

\subsection{A contact only with the prescribed
isolate}\label{a-contact-only-with-the-prescribed-isolate}

For a length-two path, let \(u\) be its middle vertex. Suppose its only
even contact outside the windmill is \(h\). Use \(uh\) as the reserved
edge. Now \(h\) is odd with no even neighbour. The other components have
the same witnesses as above; thus all components get floors, using at
most \(m\) paths. The conditions of Lemma 6.1 hold:

\begin{itemize}
\tightlist
\item
  \textbf{(i)} The retained neighbours of \(u\) outside the windmill are
  unchanged odd vertices.
\item
  \textbf{(ii)} The retained neighbours of \(h\) are unchanged odd
  vertices.
\item
  \textbf{(iii)} Every vertex other than \(u\) that is odd in \(G\) and
  adjacent to a private vertex is unchanged and odd.
\end{itemize}

Lemma 6.1 restores \(uh\) towards \(h\), increasing the endpoint count
there by one. Since \(h\) starts odd, its final endpoint count is at
least two.

\subsection{Other ordinary contacts}\label{other-ordinary-contacts}

Suppose \(u\) meets \(N\ge1\) ordinary components other than \(\{h\}\).
Keep \(uh\) if present. Denote their types by I, T1, T2, T3 according to
the preceding table. For T2 we may instead delete \(uA,uB\), a
\emph{special} preparation leaving \(C\) even with degree zero in
\(EV(J)\). At most one T2 is special; let \(\epsilon\in\{0,1\}\) count
it. If \(o\) ordinary \(u\)-edges are deleted,
\(o\equiv N+\epsilon\pmod2\).

Write \(k\) for the total deleted \(u\)-edges and
\(d_0=\mathbf1[k\text{ even}]\). Since \(u\) was odd, \(d_0\) is the
parity lower bound for its endpoint count before restoration. When a
regular choice would make \(k\) odd and T2 is available, make one T2
special. Then \(\epsilon\le d_0\). Whenever regular T2 preparations
remain, \(\mathcal D(u)\ge1\) before restoration, so their \(BC\) edges
restore towards \(B\) before the star: the retained neighbours of \(B\)
are odd vertices and \(u\). In T1, \(uB\) is absent, so the retained
neighbours of \(B\) are all odd.

Suppose a half-star fails with \(\sigma=1\) and all pending leaves
having two neighbours \(w\) with \(\mathcal D(w)=0\). Each I, T1,
regular T2 and T3 contributes at least one to \(a-b\). A special T2
contributes at least zero: if neither contact were selected, the two
pending mates would retain their endpoints and neither could have two
such neighbours.

When a private vertex is contacted, choose a spoke petal \((p_*,q_*)\),
double if possible, otherwise single with \(p_*\) contacted. A
\emph{spare} petal means any other contacted petal. We use four
schedules: a contact only at \(x\); private contacts covered by the
five-row table below; the remaining private-contact cases with
\(N\ge2\); and finally \(N=1\) of type T3.

\paragraph{\texorpdfstring{Only \(x\) is
contacted}{Only x is contacted}}\label{only-x-is-contacted}

Delete \(ux\) and the ordinary preparations, so \(k=1+o\), and use the
special-T2 rule. The vertex \(x\) is odd. A newly even \(u\) has at most
the even neighbour \(h\), and each private vertex has only its mate as a
possible even neighbour. Every component avoiding \(h\) meets deletion
support; an ordinary support vertex or \(u\) supplies a witness, while a
component containing \(x\) contains a private vertex along a retained
spoke. The component bounds therefore give at most \(m\) paths and two
endpoints at \(h\).

Restore the regular \(BC\) edges, then prescribe \(ux\) in the
half-star. Failure would imply \[
1+N-\epsilon\le1-d_0,
\] contrary to \(N\ge1\) and \(\epsilon\le d_0\).

\paragraph{\texorpdfstring{Using the endpoint at \(x\) after the
star}{Using the endpoint at x after the star}}\label{using-the-endpoint-at-x-after-the-star}

Suppose a private vertex is contacted. Use some spare petals as star
leaves, giving \(\ell\) additional contact edges. Neutralize every other
touched petal by deleting its mate edge. Delete \(up_*,xq_*\), the
\(\ell\) leaf edges and the ordinary preparations. Keep \(uq_*\), \(ux\)
and \(uh\) when present. Choose \(k=1+\ell+o\) even; then \(u,x\) are
both odd in \(J\).

Every private vertex has at most its mate as an even neighbour, and the
ordinary support vertices are witnesses as checked above. Every
component avoiding \(h\) meets this support or contains \(x\); in the
latter case a retained spoke supplies a private witness. Thus the
decomposition of \(J\) uses at most \(m\) paths and has two endpoints at
\(h\).

After the regular \(BC\) restorations, let \(d=\mathcal D(u)\ge1\).
Restore \(up_*\) towards \(p_*\), leaving \(d-1\) endpoints at \(u\),
possibly zero. Apply the half-star to the remaining \(k-1\) contact
edges. Every retained neighbour \(w\) has \(\mathcal D(w)\ge1\),
including \(x\), \(h\) if present, and \(p_*\). The remaining star is
odd, so the half-star subset has size \(a\ge k/2\). Its prospective
final endpoint count is \((d-1)+2a-(k-1)=d+2a-k\ge1\). A pending private
vertex has at most one neighbour \(w\) with \(\mathcal D(w)=0\) because
\(\mathcal D(x)\ge1\) still holds; an ordinary leaf has at most two.
Failure would therefore require every private leaf to be selected and \[
\ell+N-\epsilon\le1.
\] The following choices contradict this inequality, except in the first
row where the single remaining inward edge already finishes the star.

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}lrr@{}}
\toprule\noalign{}
Case & \(\ell\) & \(\epsilon\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(N=1\), type I, T1 or T2 & 0 & 0 \\
Odd \(N\ge3\) & 0 & 0 \\
Even \(N\), a spare single petal & 1 & 0 \\
Even \(N\ge4\), a T2 & 0 & 1 \\
\(N=2\), a T2 and a spare double petal & 2 & 1 \\
\end{longtable}
}

Restore the neutralized mate edges after the star, towards a contacted
private vertex in each petal. Its retained neighbours \(u,x\) satisfy
\(\mathcal D(u),\mathcal D(x)\ge1\). Then restore \(xq_*\) last towards
\(q_*\). The donor has \(\mathcal D(x)\ge1\), and the recipient sees
\(p_*\), whose endpoint count is at least two, and \(u\) if adjacent.
All other retained neighbours are unchanged odd vertices, so input 4
applies to both restorations. The endpoint at \(x\) is spent only in
this final step.

\paragraph{\texorpdfstring{Using the endpoint at \(x\) before or during
the
star}{Using the endpoint at x before or during the star}}\label{using-the-endpoint-at-x-before-or-during-the-star}

In the remaining \(N\ge2\) cases, \(N\) is even, there is no spare
single petal, and either no T2 exists or \(N=2\) with no spare double
petal. If \(ux\) exists, delete and prescribe it. Otherwise delete
\(xq_*\) in a double petal when available, or in the sole single petal,
for restoration before the star. Delete every private contact and use
the special-T2 rule. A newly even \(u\) retains at most the even
neighbour \(h\).

The vertex \(x\) is odd. Each private vertex is either odd with at most
one even neighbour or even with degree at most one in \(EV(J)\). When
\(ux\) is absent and the spoke petal is double, both \(uq_*\) and
\(xq_*\) are deleted, leaving \(q_*\) even with degree zero in
\(EV(J)\). Every component avoiding \(h\) meets deletion support, whose
ordinary and private vertices are witnesses. A component containing
\(x\) has a private witness along a retained spoke, since \(r\ge2\) and
at most one spoke was deleted. The decomposition of \(J\) therefore uses
at most \(m\) paths and has \(\mathcal D(h)\ge2\).

If \(ux\) is absent, first restore \(xq_*\) towards \(q_*\). Its mate
and all its other retained neighbours are odd, so input 4 of Section 2
applies and gives \(q_*\) at least one endpoint. In a single petal
\(q_*\) was odd in \(J\), so it now has at least two. After the regular
\(BC\) restorations, apply the half-star. All pending leaves have at
most two neighbours \(w\) with \(\mathcal D(w)=0\) and \(\sigma\ge1\).
In a failure every double petal would have a selected private, since
each of two pending mates would still have an endpoint at the other.
There is at most one single petal. If \(ux\) is prescribed its
contribution offsets a possible negative contribution from that petal.
Otherwise the single petal is the spoke petal, and its mate has at least
two endpoints after the early spoke restoration, forcing its contact to
be selected in a failure. The windmill contribution is therefore
nonnegative. The ordinary contribution is at least \(N-\epsilon\), so
failure implies \[
N-\epsilon\le1-d_0.
\] Since \(\epsilon\le d_0\), this contradicts \(N\ge2\).

\paragraph{One three-contact triangle}\label{one-three-contact-triangle}

The remaining case has \(N=1\) and type T3. Use \(uA\) as the reserved
edge, delete \(BC\), and keep \(uh\) if present. Prepare the windmill by
E1--E5. The vertices \(u,x,A,B,C\) are odd in \(J\). The private and
ordinary support vertices are witnesses, and a retained spoke supplies
one in a component containing \(x\). Thus the decomposition of \(J\)
uses at most \(m\) paths and has \(\mathcal D(h)\ge2\).

The extra deletion \(BC\) avoids \(u\) and the windmill. The conditions
of Lemma 6.1 hold:

\begin{itemize}
\tightlist
\item
  \textbf{(i)} The retained neighbours of \(u\) outside the windmill are
  \(B,C\), \(h\) if present, and unchanged odd vertices.
\item
  \textbf{(ii)} The retained neighbours of \(A\) are \(B,C\) and
  unchanged odd vertices.
\item
  \textbf{(iii)} Every vertex other than \(u\) that is odd in \(G\) and
  adjacent to a private vertex keeps its parity.
\end{itemize}

Lemma 6.1 gives \(\mathcal D(u)\ge1\), \(\mathcal D(A)\ge2\). Restore
\(BC\) towards \(B\): its retained neighbours \(u,A\) satisfy
\(\mathcal D(u),\mathcal D(A)\ge1\), and its other retained neighbours
are unchanged odd vertices. This keeps \(\mathcal D(h)\ge2\).

Every case contradicts the choice of \(G\). This proves Lemma 4.1.
\(\square\)

\section{8. A prescribed vertex with even
neighbours}\label{a-prescribed-vertex-with-even-neighbours}

Lemma 4.1 gives two endpoints at \(h\) when \(h\) is isolated in \(F\).
If \(h\) has even neighbours, we delete all or all but one of the
corresponding edges. In the second case we prescribe the other end of
the retained edge in a smaller graph and then transfer endpoints back to
\(h\). This is why the induction allows the prescribed vertex to change.

Suppose Theorem 1.1 is false and choose a counterexample minimizing
\((|V(G)|,|E(G)|)\), allowing the prescribed vertex to change in smaller
instances. Corollary 3.2 makes its order even, say \(2m\). The other
possible exception \(x\) is actual, since otherwise {[}FHZ{]} at \(h\)
applies. The edge \(hx\) is absent by {[}X, Theorem 1.4{]}.

Every star deletion below is centred at \(h\). Each deleted leaf \(w\)
has \(d_F(w)\le3\), since \(hx\) is absent, so Lemma 2.4 applies
throughout restoration. After deletion of the full star, every neighbour
of \(h\) in \(G\) is odd. When one even-neighbour edge \(hv\) is
retained, all other neighbours are odd and the smaller-instance theorem
gives \(\mathcal D(v)\ge2\). Thus \(\mathcal D(w)\ge1\) at every
neighbour required by the half-star input in both constructions.

First consider a cut at \(h\). If components of \(G-h\) can be grouped
into two nontrivial sides \(A,B\) with both \(d_A(h)\) and \(d_B(h)\)
positive and even, apply a smaller instance of Theorem 1.1 to each side,
or {[}FHZ{]} when the side has no \(x\). Every vertex other than \(h\)
keeps its degree and parity, so each side meets the same degree
condition in its even subgraph; both sides have fewer vertices. Obtain
two paths ending at \(h\) on each side and join one pair of ending
paths. At least two \(h\)-endpoints remain and the two ceilings minus
one equal \(m\).

If no such grouping exists, there are exactly two components with odd
local \(h\)-degrees. An even-degree component would give a valid
grouping, and four or more odd-degree components could be grouped two
against the rest. Let the resulting sides be \(A\) of odd order and
\(B\) of even order. If \(|B|\ge4\), attach a new leaf at \(h\) in
\(A\), obtaining \(A'\). Its order is \(|A'|=2m+2-|B|<2m\), and the
pendant restores \(h\)'s even parity, leaving the degree condition in
the even subgraph unchanged. A smaller instance of Theorem 1.1, or
{[}FHZ{]} when \(x\) is absent, gives a decomposition with
\(\mathcal D(h)\ge2\) and at most
\(\lceil |A'|/2\rceil=\lceil |A|/2\rceil\) paths.

For \(B\), use the one-exception ceiling from {[}FHZ{]} at \(x\) if
\(x\in B\), and input 1 of Section 2 otherwise. Here \(h\) is odd, so
every even vertex other than \(x\) has at most three even neighbours.

Trim the pendant using Lemma 2.5. If its path had at least two edges, at
least three \(h\)-endpoints remain; join one to an endpoint in \(B\)'s
decomposition. If the pendant was a one-edge path, deleting it saves one
path and leaves at least one \(h\)-endpoint on the \(A\)-side. The
vertex \(h\) is odd in \(B\), so its decomposition also supplies at
least one endpoint at \(h\). Keep the two families unjoined: their
endpoint counts at \(h\) add to at least two, and their path counts sum
to at most \[
\left\lceil\frac{|A'|}{2}\right\rceil-1+
\left\lceil\frac{|B|}{2}\right\rceil=m,
\] since \(|A|+|B|=2m+1\), with \(|A|\) odd and \(|B|\) even.

The remaining case \(|B|=2\) makes \(B\) a single edge \(hw\). Then
\(G-\{h,w\}=A-h\) is connected, since \(A-h\) is the other component of
\(G-h\). For \(d_F(h)=0\), use Lemma 4.1. For odd \(d_F(h)>0\), delete
the full even-neighbour star and call the resulting graph \(H\). Its
centre \(h\) and all deleted leaves become odd; every vertex odd in
\(G\) stays odd, and \(x\) keeps its parity. Thus \(x\) is the only
possible exception in \(EV(H)\). If \(H\) is connected, its
one-exception ceiling on all \(2m\) vertices gives at most \(m\) paths.
Otherwise \(H\) consists of \(hw\) and the connected remainder of order
\(2m-2\). The latter's one-exception ceiling uses at most \(m-1\) paths;
the one-edge path \(hw\) brings the total to at most \(m\). In both
cases Lemma 2.1 restores the odd star and gives \(\mathcal D(h)\ge2\),
using Lemma 2.4. For positive even \(d_F(h)\), retain one edge \(hv\) to
an even neighbour and delete the others. The resulting graph \(H\) is
connected through \(hv,hw\), has fewer edges, and has \(h\) odd and
\(v\) even and of positive degree. Every even vertex outside \(\{v,x\}\)
has at most three even neighbours. Apply a smaller instance of Theorem
1.1 with \(v\) prescribed; then restore the odd missing star at \(h\).
Its required neighbours each have an endpoint and its pending leaves
have degree at most three in \(F\), leaving \(\mathcal D(h)\ge2\).

Thus \(h\) is not a cut vertex in a minimum counterexample. The same
three cases finish it. If \(d_F(h)=0\), Lemma 4.1 applies. Odd
\(d_F(h)\) allows full-star deletion; a neighbour odd in \(G\) keeps the
remaining graph connected, and the one-exception ceiling followed by
odd-star restoration gives \(\mathcal D(h)\ge2\). Positive even
\(d_F(h)\) allows the retained-edge deletion, which leaves a connected
graph with fewer edges because \(h\) is not a cut vertex. Its retained
neighbour \(v\) stays even and has positive degree, so a smaller
instance of Theorem 1.1 and odd-star restoration apply. Every case is
contradictory. This proves Theorem 1.1 and Corollary 1.2.

\section{9. Scope}\label{scope}

Theorem 1.1 prescribes two endpoints at one member of the pair at a
time. At even order, obtaining them at both members in a common
partition can require an extra path, as \(K_4\) minus an edge shows
(Section 3). The endpoint conclusions concern at most two prescribed
even vertices. Botler and Sambinelli prove that a connected simple graph
\(G\) has a floor decomposition or is a SET graph whenever \(EV(G)\) is
a subgraph of a graph whose blocks are subcubic and whose components are
either subcubic or have at most one block containing a triangle {[}BS,
Theorem 15{]}. The ceiling bound follows in either case. Take a tree
\(T\) with three degree-four vertices and attach a new leaf to each
odd-degree vertex of \(T\). The resulting graph \(G\) has \(EV(G)=T\),
which satisfies the block condition and has at least three exceptions.

The graph \(K_{2,4}\) satisfies the two-exception condition: every
vertex is even and exactly two have degree four in \(F\). As a
2-connected graph of maximum degree four, it would lie in one block of
any containing graph, preventing that block from being subcubic. Thus
neither hypothesis implies the other. The unrestricted three-exception
problem and Gallai's conjecture for a general connected graph remain
open.

\section{10. Formalization}\label{formalization}

Palomar record PALOMAR-2026-10-04-000006, version 1 {[}P{]}, registers
the Lean 4 formalizations of Theorem 1.1, Corollary 1.2, Proposition 3.1
and Corollary 3.2. The declared challenges in the namespace
\texttt{Gallai.Submission} correspond to the manuscript as follows.

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
Manuscript result & Lean declaration \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Theorem 1.1 & \texttt{prescribed\_endpoint} \\
Corollary 1.2 & \texttt{ceiling\_bound} \\
Proposition 3.1 & \texttt{simultaneous\_floor\_add\_one} \\
Corollary 3.2 & \texttt{odd\_order\_simultaneous} \\
\end{longtable}
}

\texttt{Challenge.lean} states these results using Mathlib's graphs and
paths; \texttt{Solution.lean} proves them. The statements use nonempty
simple paths and the same degree conditions, path budgets and endpoint
counts as those above. The proofs depend only on \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. The registered proofs
were accepted by Lean's kernel and by the independent NanoDa and con-ron
checkers. The record preserves the source, pinned dependencies and
verification evidence.

\section{AI assistance}\label{ai-assistance}

OpenAI Codex and other AI tools assisted with mathematical exploration,
Lean formalization, and manuscript preparation. The author reviewed the
AI-assisted material and takes full responsibility for the manuscript.

\section{References}\label{references}

{[}BS{]} F. Botler and M. Sambinelli, \emph{Towards Gallai's path
decomposition conjecture}, Journal of Graph Theory 97 (2021), 161--184.
\href{https://arxiv.org/abs/1911.04546}{Author version}.

{[}FHZ{]} G.-H. Fan, J.-F. Hou and C.-X. Zhou, \emph{Gallai's Conjecture
on Path Decompositions}, Journal of the Operations Research Society of
China 11 (2023), 439--449.
\href{https://doi.org/10.1007/s40305-022-00435-3}{Publisher}.

{[}L{]} L. Lovász, \emph{On covering of graphs}, in \emph{Theory of
Graphs} (Proc. Colloq., Tihany, 1966), Academic Press, New York, 1968,
231--236.

{[}Fan{]} G. Fan, \emph{Path decompositions and Gallai's conjecture},
Journal of Combinatorial Theory, Series B 93 (2005), 117--125.
\href{https://doi.org/10.1016/j.jctb.2004.09.008}{Publisher}.

{[}X{]} M. Xie, \emph{On Gallai's path decomposition conjecture},
Filomat 37:17 (2023), 5829--5834.
\href{https://doi.org/10.2298/FIL2317829X}{DOI}.
\href{https://www.pmf.ni.ac.rs/filomat-content/2023/37-17/37-17-23-19729.pdf}{Publisher
manuscript}.

{[}BBB{]} A. Blanché, M. Bonamy and N. Bonichon, \emph{Gallai's path
decomposition in planar graphs}, arXiv:2110.08870 (2021; version 2,
2022). \href{https://arxiv.org/abs/2110.08870v2}{Author version 2}.

{[}P{]} I. A. Shaik, \emph{Gallai's conjecture with two exceptional even
vertices}, Palomar, PALOMAR-2026-10-04-000006, version 1 (2026).
\href{https://palomar-registry.org/entry?id=PALOMAR-2026-10-04-000006&version=1}{Registered
formalization}.

\end{document}